\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[american]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{microtype}
\usepackage[prevent-all]{widows-and-orphans}
\usepackage{needspace}
\usepackage{etoolbox}
\pretocmd{\section}{\needspace{5\baselineskip}}{}{}
\pretocmd{\subsection}{\needspace{4\baselineskip}}{}{}
\usepackage[hidelinks,pdfusetitle,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{
  pdftitle={Limits of uniform linear extensions are extremal: proof of conjectures of Brightwell–Luczak and Vershik},
  pdfauthor={Benoit Vignali},
  pdfsubject={60C05; 06A07; 60G09; 60J50; 46L05},
  pdfkeywords={linear extensions, order-invariant measures, causal sets, central measures, Martin boundary, Bauer simplex, Young graph, traces of AF-algebras, formal verification},
  pdflang={en-US},
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\archivedoi}{10.5281/zenodo.25607296}

\title[Limits of uniform linear extensions are extremal]{Limits of uniform linear extensions are extremal: proof of conjectures of Brightwell--Luczak and Vershik}
\author{Benoit Vignali}
\address{Independent researcher, France}
\email{b.vignali.research@gmail.com}
\urladdr{\href{https://orcid.org/0009-0007-3541-4077}{ORCID 0009-0007-3541-4077}}

\begin{document}
\begin{abstract}
We prove that every weak limit of uniform random linear extensions of finite labeled posets, with sizes tending to infinity, is an extremal order-invariant measure. The posets need not be nested or related in any way. This proves a conjecture of Brightwell and Luczak (2011): an order-invariant measure on causal sets that is generated by a single outcome is extremal. When repeated labels are allowed, the extremal order-invariant measures are exactly these limits. They therefore form a closed set, and the order-invariant measures form a Bauer simplex. We deduce a conjecture of Vershik (2013). Consider an infinite poset in which every element is above finitely many others and which has finitely many down-sets of each finite size. The ergodic central measures on the infinite paths in the graph of its finite down-sets form a weakly closed set, and so do the indecomposable normalized traces of the corresponding AF-algebra. This covers the Young graphs of all dimensions. For the proof, we reveal a uniform linear extension from the end. This gives a martingale whose increments are controlled, uniformly over all finite posets, by a correlation inequality of Fishburn type. The main results, except for the simplex property, are also proved formally in Lean~4, with traces represented by functions on the graph.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Build an infinite partially ordered set one element at a time, each new element being placed above some (possibly none) of the earlier ones and below none. Suppose that the order in which the elements arrived carries no information: once a finite part has been built, all the orders in which it could have been built are equally likely. How much freedom is left in the law of such a process? Brightwell and Luczak~\cite{BL1,BL2} called these laws \emph{order-invariant}. They contain exchangeable sequences, the central measures on Young's lattice, and the classical sequential growth models of causal set theory, where the condition is the \emph{discrete general covariance} of Rideout and Sorkin~\cite{RS}.

An \emph{outcome} $\omega$ records the labels of the elements, which are numbers in $[0,1]$, in their order of arrival, together with the partial order between the arrivals. We write $\Omega$ for the space of outcomes. Weak convergence of laws on $\Omega$ means weak convergence of the labels and relations of the first $k$ elements, for every $k$. Precise definitions are in Section~\ref{sec:setting}.

Order-invariant measures form a convex set, and each of them is a unique mixture of extremal ones~\cite[Corollary~7.6]{BL1}. An extremal measure $\mu$ can be read off a single sample: for $\mu$-almost every $\omega$, if one reshuffles the first $k$ elements of $\omega$ uniformly among all admissible orders and lets $k \to \infty$, the resulting laws converge weakly to $\mu$ \cite[Theorems~7.2 and~7.3]{BL1}. One then says that $\omega$ \emph{generates} $\mu$. Brightwell and Luczak suspected that the converse holds.

\begin{conjecture}[{Brightwell and Luczak~\cite[Conjecture~7.7]{BL1}}]\label{conj:BL}
If $\mu$ is an order-invariant measure that is generated by some $\omega \in \Omega$, then $\mu$ is extremal.
\end{conjecture}

In other words, if one outcome generates $\mu$, then $\mu$-almost every outcome does. Brightwell and Luczak proved the conjecture when the set of outcomes that generate $\mu$ has positive $\mu$-measure \cite[Theorem~7.8]{BL1}. The difficulty is that a single $\omega$ may be completely atypical for~$\mu$, so that almost-sure statements say nothing about it. Reshuffling the first $k$ elements of $\omega$ means taking a uniform linear extension of a finite poset with $k$ elements, so the conjecture is a statement about limits of finite posets. We prove it in that generality. Unlike~\cite{BL1}, we also allow laws under which labels are repeated with positive probability; Section~\ref{sec:setting} explains why this makes no difference for the conjecture.

\begin{theorem}\label{thm:main}
Let $(Q_n)$ be any sequence of finite posets with elements labeled in $[0,1]$, with $\abs{Q_n} \to \infty$. If the uniform random linear extensions of the $Q_n$ converge weakly to a probability measure $\mu$ on $\Omega$, then $\mu$ is order-invariant and extremal. In particular, Conjecture~\ref{conj:BL} is true.
\end{theorem}

No relation between the $Q_n$ is assumed. Since the $Q_n$ are arbitrary, we need an estimate that holds for every finite poset, with constants that do not depend on the poset. It says that knowing which elements arrive early hardly changes, on average, the probability of any given event about the beginning of a uniform linear extension.

\begin{theorem}[Uniform decoupling]\label{thm:dec}
Let $\zeta_1 \zeta_2 \cdots \zeta_N$ be a uniform random linear extension of a poset $Q$ with $N$ elements, let $1 \le k \le j \le N$, and let $\Xi_j = \{\zeta_1, \dots, \zeta_j\}$. For every function $h$ of $\zeta_1, \dots, \zeta_k$ with values in $[0,1]$,
\begin{equation}\label{eq:dec}
  \EE\bigl(\EE[h \mid \Xi_j] - \EE[h]\bigr)^2 \le k^2 \Bigl(\frac1j - \frac1N\Bigr).
\end{equation}
\end{theorem}

For fixed $k$, the bound tends to $0$ as $j \to \infty$, uniformly over all posets with $N \ge j$ elements. It is not the best bound known: a sharper one follows from work of Leake, Lindberg and Oveis Gharan~\cite{LLO} on random walks on distributive lattices (Remark~\ref{rem:sharp}). We give a short direct proof.

\subsection*{Idea of the proof}
Reveal a uniform linear extension of $Q$ from the end, one element at a time. The conditional expectation of $h$ is then a martingale: it starts at $\EE[h]$, and it equals $\EE[h \mid \Xi_j]$ when $j$ elements remain. When $m > k$ elements remain, they form a down-set $D$, and the next element to be revealed is a maximal element $z$ of $D$. An inequality of Fishburn type says that removing $z$ from $D$ changes the law of the first $k$ elements by at most $k/m$ in total variation, whatever the poset. The increments of a martingale are orthogonal, so the variance of $\EE[h \mid \Xi_j]$ is at most $\sum_{m>j} k^2/m^2 < k^2/j$.

Theorem~\ref{thm:dec} implies extremality as follows. Let $\mu$ be a weak limit as in Theorem~\ref{thm:main}, and let $h$ now be a continuous function, with values in $[0,1]$, of the labels and relations of the first $k$ elements of an outcome. Suppose that $\mu = \alpha \mu_1 + (1-\alpha) \mu_2$ with $0 < \alpha < 1$ and $\mu_1$, $\mu_2$ order-invariant. Under each of the three measures, the mean of $h$ is the mean of its average over all admissible orders of the first $j$ elements, and this average is the same function of the outcome for all three. For large $j$ it is nearly constant under~$\mu$, hence also under $\mu_1$ and $\mu_2$, which have bounded densities with respect to~$\mu$. So $h$ has the same mean under $\mu_1$ and~$\mu_2$.

\subsection*{The set of extremal measures}
In~\cite{BL1} the labels of a growth process are almost surely distinct. The order-invariant measures with this property do not form a closed set: for an antichain with independent labels, uniform in $[0,1/n]$, the limit has all labels equal to~$0$. (The closedness theorem \cite[Theorem~6.5]{BL1} concerns all invariant probability measures on~$\Omega$.) This is why we allow repeated labels.

\begin{corollary}\label{cor:closed}
When repeated labels are allowed, the extremal order-invariant measures on $\Omega$ are exactly the weak limits of uniform linear extensions of finite labeled posets with sizes tending to infinity. They form a closed set, so the order-invariant measures form a Bauer simplex, that is, a Choquet simplex whose set of extreme points is closed.
\end{corollary}

If all labels are equal to $0$, only the order remains, and an order-invariant measure is a law of random growth that satisfies discrete general covariance. Corollary~\ref{cor:closed} then reads: every covariant growth law is a unique mixture of pure (that is, extremal) ones, and the pure ones are exactly the limits of finite posets read along a uniformly random linear extension. The existence and uniqueness of the mixture are not new (see \cite[Corollary~7.6]{BL1} for distinct labels); that every pure law is such a limit also follows from \cite[Theorems~7.2 and~7.3]{BL1}. What is new is the converse, that every such limit is pure, and hence that the pure laws form a closed set. Neither statement lists the extremal measures explicitly. Brightwell and Luczak explain why a complete classification seems out of reach~\cite[Section~1]{BL1}.

\subsection*{A conjecture of Vershik}
Let $P$ be an infinite poset in which every element is above finitely many others and which has finitely many down-sets of each finite size. The finite down-sets of $P$, ordered by inclusion, form a distributive lattice. Its Hasse diagram $\Gamma(P)$ is a graded graph with finite levels: an edge adds one element. For $P = \{0,1,2,\dots\}^d$ it is the $d$-dimensional Young graph, whose usual case is $d=2$. An infinite path from $\emptyset$ in $\Gamma(P)$ adds the elements of a down-set of $P$ one at a time. A probability measure on these paths is \emph{central} if, for every $n$, given the vertices of the path from level $n$ on, all paths from $\emptyset$ to its vertex of level $n$ are equally likely; the \emph{ergodic} central measures are the extreme ones. Central measures correspond to the normalized traces of the AF-algebra with Bratteli diagram $\Gamma(P)$, and ergodic ones to indecomposable traces; see~\cite[Theorem~1]{V13}. Vershik~\cite[Conjecture~1]{V13} conjectured that the indecomposable traces always form a weakly closed set, in particular for the Young graphs of all dimensions.

\needspace{9\baselineskip}
\begin{corollary}\label{cor:vershik}
Let $P$ be an infinite poset in which every element is above finitely many others and which has finitely many down-sets of each finite size. The ergodic central measures on the infinite paths of $\Gamma(P)$ form a weakly closed set. They are exactly the weak limits of uniform random paths from $\emptyset$ to vertices of $\Gamma(P)$ whose levels tend to infinity. In particular, Vershik's Conjecture~1 is true.
\end{corollary}

The assumptions on $P$ make $\Gamma(P)$ a Bratteli diagram in the sense of~\cite{V13}, that is, a locally finite graded graph with one initial vertex and no final vertices. Closedness was already known in several cases where the ergodic measures are known explicitly: for $d = 2$ by Thoma's theorem, as noted in~\cite{V13}, for the Pascal graphs by de Finetti's theorem, and for the comb graph by Nikitin~\cite{Nik}. Vershik~\cite[Theorem~2]{V14} also proved closedness for graded graphs that satisfy a compactness condition for his internal metric. He considered it most likely that the multidimensional Young graphs are standard in the sense of that paper~\cite[Section~5.2]{V14}.

Corollary~\ref{cor:vershik} does not describe the ergodic measures. A description is the subject of a further conjecture of Vershik~\cite[Section~6.1, Conjecture~2]{V16}, in terms of monotone functions on the set of minimal infinite down-sets of~$P$, that is, the infinite down-sets without maximal elements~\cite[Section~1.1]{V22}. He attributes the case of the higher-dimensional Young graphs to joint work with Kerov in the 1980s, and wrote in 2016 that it was close to being proved. In 2021 he listed as open, for the same graphs, the question whether an ergodic central measure is determined by its frequencies~\cite[Problem~1]{V21}. Our result does not answer these questions.

\subsection*{Related work}
For a graded graph, the question behind Theorem~\ref{thm:main} is whether every point of the Martin boundary is minimal, that is, whether every limit of uniform random paths to vertices of growing level is an ergodic central measure. For general graded graphs the answer is negative, even for the vertices of a single path. Suppose that level $1$ consists of $a_1$ and $b_1$, both joined to $\emptyset$, and level $n \ge 2$ of $a_n$, $b_n$ and $t_n$, with edges $a_{n-1} \to a_n$, $b_{n-1} \to b_n$ and $a_{n-1}, b_{n-1}, t_{n-1} \to t_n$ (without $t_1$). There are $2(n-1)$ paths to $t_n$, and for fixed $k$ all but $2(k-1)$ of them follow $(a_i)$ or $(b_i)$ up to level $k$. So the uniform random path to $t_n$ converges to a law that follows $(a_i)$ or $(b_i)$ forever, each with probability $\frac12$. This law is central but not ergodic. Vershik and Malyutin~\cite[Section~6]{VM} give a natural example of a graph with nonminimal points in its Martin boundary, which comes from random walks on trees.

For some graphs every point of the Martin boundary has been proved to be minimal, by methods specific to each: the zigzag graph (Tarrago~\cite{Tar}, conjectured by Gnedin and Olshanski) and the Young--Fibonacci graph (completed by Bochkov and Evtushevsky~\cite{BE}, after work of Goodman and Kerov and of Gnedin and Kerov). Closest to our work is the Hoffman graph of unlabeled non-plane rooted trees. For it, Zhang~\cite[Theorem~A and Corollary~B]{Zha} described the Martin boundary explicitly and proved that all its points are minimal and that the central measures form a Bauer simplex. That case corresponds to growing posets that are rooted trees, and Zhang's method is different. Corollary~\ref{cor:closed} gives no explicit description, but covers all posets. Central measures for the graphs $\Gamma(P)$ are studied by Vershik in~\cite{V21}, with the same involutions $s_i$ as in~\cite{BL1}, and in~\cite{V22}.

When the elements of a finite poset are read in a uniformly random order, without the constraint of being a linear extension, the analogous statement is known: the limits of finite unlabeled posets correspond to the extreme points of the set of laws of exchangeable random infinite posets (Janson~\cite[Theorems~1.15(ii) and~1.17]{Jan}).

\subsection*{Formal verification}
Theorem~\ref{thm:main}, Conjecture~\ref{conj:BL} (with almost surely distinct labels, as in~\cite{BL1}), Theorem~\ref{thm:dec} and Corollaries~\ref{cor:closed} and~\ref{cor:vershik} have also been proved in the Lean~4 proof assistant with the Mathlib library, with two exceptions. The Lean files do not prove that the order-invariant measures form a Choquet simplex, which is a standard fact. They also do not contain AF-algebras. A normalized trace is represented there by its values on the rank-one projections of the matrix blocks at each level, that is, by a nonnegative function on the vertices of the graph that equals $1$ at the initial vertex and whose value at each vertex is the sum of its values at the immediate successors of this vertex. In this form, Vershik's conjecture is proved for every distributive lattice whose Hasse diagram is a Bratteli diagram (theorem \texttt{BL.vershik\_conjecture1\_lattice}). The formal proof follows the paper, with two main differences. The correlation inequality behind Lemma~\ref{lem:contraction} is not quoted but proved, from the FKG inequality and Stanley's volume formula for order polytopes, which was formalized earlier by the author~\cite{Vig}. In Corollary~\ref{cor:closed}, a compactness argument replaces the convergence of reversed martingales. The files, with a list of the formal statements and instructions to check them, are archived at \href{https://doi.org/\archivedoi}{doi:\archivedoi}.

\subsection*{Organization}
Section~\ref{sec:setting} fixes the setting. Section~\ref{sec:decoupling} proves Theorem~\ref{thm:dec}, Section~\ref{sec:limits} deduces Theorem~\ref{thm:main} and Corollary~\ref{cor:closed}, and Section~\ref{sec:vershik} proves Corollary~\ref{cor:vershik}.

\section{Setting}\label{sec:setting}

We follow~\cite{BL1}. An outcome is a pair $\omega = (x_1 x_2 \cdots, <_\omega)$, where the labels $x_i$ are in $[0,1]$ and $<_\omega$ is a partial order on $\N = \{1,2,\dots\}$ such that $a <_\omega b$ implies $a < b$. The integer $a$ stands for the $a$-th element to arrive, and $x_a$ is its label. The space $\Omega$ of outcomes is a closed subset of $[0,1]^{\N} \times \{0,1\}^{\N\times\N}$ with the product topology, hence compact and metrizable. The \emph{first $k$ entries} of $\omega$ are the labels $x_1, \dots, x_k$ and the restriction of $<_\omega$ to $\{1,\dots,k\}$. Probability measures on $\Omega$ are Borel, and convergence is weak convergence; it amounts to weak convergence of the laws of the first $k$ entries for every~$k$.

For $i \ge 1$, let $s_i \colon \Omega \to \Omega$ exchange the $i$-th and $(i+1)$-st elements, with their labels and relations, if $i$ and $i+1$ are incomparable in $<_\omega$, and do nothing otherwise. The map $s_i$ is a continuous involution. A probability measure on $\Omega$ is \emph{order-invariant} if it is invariant under all the $s_i$; by \cite[Theorem~6.2]{BL1} this is equivalent to the definition by linear extensions given there. It is \emph{extremal} if it is not a nontrivial convex combination of two different order-invariant measures.

In~\cite{BL1} the labels are also required to be almost surely distinct. We do not require this. If $\mu$ has almost surely distinct labels, then so do the components of every nontrivial convex combination equal to $\mu$. Thus extremality of $\mu$ means the same in both classes, and proving Conjecture~\ref{conj:BL} in the larger class proves it as stated.

Let $\nu^k(\cdot)(\omega)$ be the law of the outcome obtained from $\omega$ by rearranging its first $k$ elements according to a uniform linear extension of the order that $\omega$ induces on them; all labels and relations move with the elements. Let $\Lambda_k$ be the group generated by $s_1, \dots, s_{k-1}$. It is finite, because on each of the finitely many sets where the order induced on $\{1, \dots, k\}$ is fixed, every $s_i$ with $i<k$ acts as a fixed permutation of the first $k$ elements and maps this set onto one of these sets. Any two linear extensions of a finite poset are connected by exchanges of adjacent incomparable elements. So $\Lambda_k$ acts transitively on the linear extensions of the order induced by $\omega$ on its first $k$ elements. Here the elements are kept distinct even if their labels coincide, since the exchanges depend only on the order. A uniform random element of $\Lambda_k$ therefore produces a uniform linear extension. Hence, for every bounded Borel function $h$,
\begin{equation}\label{eq:group}
  \nu^k(h)(\omega) = \frac{1}{\abs{\Lambda_k}} \sum_{g \in \Lambda_k} h(g\omega) .
\end{equation}
An order-invariant measure $\mu$ is invariant under $\Lambda_k$, so
\begin{equation}\label{eq:inv}
  \mu(h) = \EE_\mu\bigl[\nu^k(h)\bigr].
\end{equation}
Conversely, a probability measure that satisfies~\eqref{eq:inv} for all $k$ and $h$ is order-invariant, since $\nu^k(h \circ s_i) = \nu^k(h)$ for $i<k$. For almost surely distinct labels this is \cite[Theorem~4.2]{BL1}.

The outcome $\omega$ \emph{generates} $\mu$ if $\nu^k(\cdot)(\omega) \to \mu$ weakly. Brightwell and Luczak state this definition for a fixed causal set $P$, with weak convergence on the space of the infinite sequences of distinct elements of $P$ whose initial segments are down-sets. In the metric that they use in~\cite[Section~3]{BL2}, two such sequences are close if they agree on a long initial segment. The map that sends a sequence to its labels and relations is then continuous into~$\Omega$ and commutes with the rearrangements, so their hypothesis on $\omega$ implies ours. Extremality is the same in both settings~\cite[Section~5]{BL2}.

For a finite poset $Q$ with elements labeled in $[0,1]$, not necessarily distinctly, let $\nu^Q$ be the law of the sequence of labels and relations of a uniform linear extension $\zeta_1 \cdots \zeta_N$ of~$Q$. It is a law on the first $N = \abs{Q}$ entries. If $\abs{Q_n} \to \infty$, then $\nu^{Q_n} \to \mu$ means that for every $k$ the law of the first $k$ entries under $\nu^{Q_n}$ converges weakly to that under~$\mu$. If $Q_k$ is the poset formed by the first $k$ elements of $\omega$, then $\nu^{Q_k}$ and $\nu^k(\cdot)(\omega)$ give the same law to the first $k$ entries. Hence $\omega$ generates $\mu$ if and only if $\nu^{Q_k} \to \mu$, and the last assertion of Theorem~\ref{thm:main} is a special case of the first.

\section{Proof of the decoupling theorem}\label{sec:decoupling}

Write $e(D)$ for the number of linear extensions of a finite poset $D$, and $\PP^D$ for the law of a uniform linear extension $\zeta_1 \cdots \zeta_{\abs{D}}$ of $D$. The next lemma says that removing a maximal element from a large poset hardly changes the first $k$ elements of its uniform linear extension, for fixed $k$.

\begin{lemma}\label{lem:contraction}
Let $D$ be a poset with $m \ge 2$ elements, let $z$ be a maximal element of $D$, and let $1 \le k < m$. For every sequence $w = w_1 \cdots w_k$ of elements of $D \setminus \{z\}$,
\begin{equation}\label{eq:contraction}
  \PP^D(\zeta_1 \cdots \zeta_k = w) \ge \Bigl(1 - \frac{k}{m}\Bigr)\, \PP^{D \setminus \{z\}}(\zeta_1 \cdots \zeta_k = w).
\end{equation}
\end{lemma}

\begin{proof}
First let $k = 1$. If $x = w_1$ is not minimal in $D \setminus \{z\}$, then the right-hand side is zero. Otherwise $x$ is minimal in $D$, because $z$ is maximal. Set $f(S) = e(S)/\abs{S}!$. An inequality of Chan and Pak~\cite[Theorem~3.4]{CP}, which generalizes Fishburn's~\cite{Fis}, gives
\begin{equation}\label{eq:fish}
  f(D \setminus \{x\})\, f(D \setminus \{z\}) \ge f(D \setminus \{x,z\})\, f(D);
\end{equation}
in the notation of~\cite{CP}, take the lower ideals $\{x\}$ and $\emptyset$ and the upper ideals $\{z\}$ and $\emptyset$. Writing out the factorials in~\eqref{eq:fish}, we get
\begin{equation*}
  \PP^D(\zeta_1 = x) = \frac{e(D \setminus \{x\})}{e(D)} \ge \frac{m-1}{m} \cdot \frac{e(D \setminus \{x,z\})}{e(D \setminus \{z\})} = \Bigl(1 - \frac1m\Bigr)\, \PP^{D \setminus \{z\}}(\zeta_1 = x).
\end{equation*}
In general we may assume that $w$ is the beginning of a linear extension of $D \setminus \{z\}$, since otherwise the right-hand side of~\eqref{eq:contraction} is zero. Given $\zeta_1 = w_1$, the rest of a uniform linear extension of $D$ is a uniform linear extension of $D \setminus \{w_1\}$, and similarly for $D \setminus \{z\}$. Applying the case $k=1$ to $D$, $D \setminus \{w_1\}$, $D \setminus \{w_1, w_2\}$ and so on gives the factor $\prod_{i=0}^{k-1} \frac{m-i-1}{m-i} = \frac{m-k}{m}$.
\end{proof}

The case $k=1$ is the comparison used in~\cite[Lemma~13.3 and Corollary~13.4]{Who}, where a direct proof is also given.

\begin{proof}[Proof of Theorem~\ref{thm:dec}]
For $k \le i \le N$ let $M_i$ be the mean of $h$ under $\PP^{\Xi_i}$. Given $\zeta_{i+1}, \dots, \zeta_N$, the set $\Xi_i$ is known and $\zeta_1 \cdots \zeta_i$ is a uniform linear extension of it. Hence
\begin{equation*}
  M_i = \EE[h \mid \zeta_{i+1}, \dots, \zeta_N] = \EE[h \mid \Xi_i],
\end{equation*}
and $M_N, M_{N-1}, \dots, M_k$ is a martingale that starts at $M_N = \EE[h]$; its $\sigma$-fields are those generated by $\zeta_{i+1}, \dots, \zeta_N$, which grow as $i$ decreases.

Let $k \le i < N$ and $m = i+1$. Lemma~\ref{lem:contraction} with $D = \Xi_m$ and $z = \zeta_m$ bounds the law of $\zeta_1 \cdots \zeta_k$ under $\PP^{\Xi_m}$ from below by $1 - k/m$ times its law under $\PP^{\Xi_i}$. The first law is therefore a mixture of the second, with weight $1-k/m$, and of some other law, with weight $k/m$. Since $0 \le h \le 1$, we get $\abs{M_i - M_m} \le k/m$. The increments of a martingale are orthogonal, so
\begin{equation*}
  \EE(M_j - \EE[h])^2 = \sum_{m=j+1}^{N} \EE(M_{m-1} - M_m)^2
  \le \sum_{m=j+1}^{N} \frac{k^2}{m^2} \le k^2 \Bigl(\frac1j - \frac1N\Bigr). \qedhere
\end{equation*}
\end{proof}

\begin{remark}\label{rem:sharp}
For fixed $k$ the order $1/j$ in~\eqref{eq:dec} cannot be improved. Let $Q$ consist of two disjoint chains with $N/2$ elements each, let $N \ge 2j$ be even, and let $h$ be the indicator of the event that $\zeta_1$ is in the first chain. If $\Xi_j$ contains $a$ elements of the first chain, then $\EE[h \mid \Xi_j] = a/j$. The number $a$ is hypergeometric with variance $\frac{j(N-j)}{4(N-1)} \ge \frac{j}{8}$, because $N \ge 2j$. So the left-hand side of~\eqref{eq:dec} is at least $\frac{1}{8j}$. The function $h$ must be fixed in advance: for an antichain, for $k=1$ and for each set $S$ with $j$ elements, the supremum over $h$ of $\abs{\EE[h \mid \Xi_j = S] - \EE[h]}$ equals $1-j/N$, attained by the indicator of $\zeta_1 \in S$.

The dependence on $k$ can be improved. The sets $\Xi_1 \subset \Xi_2 \subset \cdots$ form a uniform random maximal chain in the lattice of down-sets of $Q$. For $k < j < N$, consider the random walk that alternates between levels $k$ and $j$ of this lattice, moving according to the conditional laws of $\Xi_j$ given $\Xi_k$ and of $\Xi_k$ given $\Xi_j$. Given $\Xi_k$, the word $\zeta_1 \cdots \zeta_k$ and the set $\Xi_j$ are independent. So $\EE[h \mid \Xi_j]$ is constant if one of the two levels has a single element. Otherwise the second largest eigenvalue of the walk is the maximal correlation between $\Xi_k$ and $\Xi_j$. By the results of Leake, Lindberg and Oveis Gharan~\cite[Theorems~1.9, 5.7 and~7.2 and Corollaries~7.1 and~9.2]{LLO}, applied to the maximal chains of this lattice with $d = N-1$ and constant weights, this eigenvalue is at most $\bigl(\frac{k(N-j)}{j(N-k)}\bigr)^{1/2}$. By the conditional independence, $\EE[h \mid \Xi_j]$ is the conditional expectation of $\EE[h \mid \Xi_k]$ given $\Xi_j$, so
\begin{equation*}
  \operatorname{Var}\bigl(\EE[h \mid \Xi_j]\bigr) \le \frac{k(N-j)}{j(N-k)} \operatorname{Var}(h) \le \frac{k}{4j},
\end{equation*}
because $\operatorname{Var}(h) \le \frac14$ and $N-j \le N-k$.
\end{remark}

\section{Limits of finite posets}\label{sec:limits}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Invariance.} Fix $i$, and let $h$ be a continuous function on $\Omega$ that depends only on the first $m > i$ entries. If $\abs{Q_n} \ge m$, then $\nu^{Q_n}$ gives $h$ and $h \circ s_i$ the same integral, because $s_i$ permutes the linear extensions of $Q_n$. Both functions are continuous, so $\mu$ also gives them the same integral. Such functions $h$ are dense in $C(\Omega)$ as $m$ varies, so $\mu$ is order-invariant.

\emph{Passing to the limit.} Let $h \colon \Omega \to [0,1]$ be continuous and depend only on the first $k$ entries, and let $j \ge k$. The function $X_j = \nu^j(h)$ is continuous on $\Omega$, because the order induced on $\{1,\dots,j\}$ is locally constant. Let $N = \abs{Q_n} \ge j$, let $\zeta_1 \cdots \zeta_N$ be a uniform linear extension of $Q_n$, and let $\omega$ be its finite sequence of labels and relations, which has law $\nu^{Q_n}$. We can evaluate $h$ and $X_j$ at $\omega$, since they depend only on the first $j$ entries. Then $h(\omega)$ is a function of $\zeta_1, \dots, \zeta_k$. Given $\Xi_j$, the sequence $\zeta_1 \cdots \zeta_j$ is a uniform linear extension of $\Xi_j$, so $\EE[h(\omega) \mid \Xi_j]$ is the average of $h$ over all admissible orders of the first $j$ elements, that is, $X_j(\omega)$. Theorem~\ref{thm:dec} and the Cauchy--Schwarz inequality give $\EE_{\nu^{Q_n}}\abs{X_j - \nu^{Q_n}(h)} \le k\, j^{-1/2}$. Let $n \to \infty$ with $j$ fixed. Then $\nu^{Q_n}(h) \to \mu(h)$, and $\abs{X_j - \mu(h)}$ is a continuous function of the first $j$ entries, so
\begin{equation}\label{eq:limit}
  \EE_\mu\abs{X_j - \mu(h)} \le k\, j^{-1/2}.
\end{equation}

\emph{Extremality.} Suppose that $\mu = \alpha\mu_1 + (1-\alpha)\mu_2$ with $0 < \alpha < 1$ and $\mu_1$, $\mu_2$ order-invariant. By~\eqref{eq:inv}, $\mu_1(h) = \EE_{\mu_1}[X_j]$. Since $\mu_1 \le \alpha^{-1}\mu$, the bound~\eqref{eq:limit} gives
\begin{equation*}
  \abs{\mu_1(h) - \mu(h)} \le \EE_{\mu_1}\abs{X_j - \mu(h)} \le \alpha^{-1}\,\EE_\mu\abs{X_j - \mu(h)} \le \alpha^{-1} k\, j^{-1/2}.
\end{equation*}
Letting $j \to \infty$ gives $\mu_1(h) = \mu(h)$. The linear combinations of such functions $h$ are dense in $C(\Omega)$ as $k$ varies. Hence $\mu_1 = \mu$, and $\mu$ is extremal.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:closed}]
By Theorem~\ref{thm:main}, limits of uniform linear extensions of finite labeled posets with sizes tending to infinity are extremal. Conversely, let $\mu$ be extremal. We show that $\mu$-almost every $\omega$ generates $\mu$; then $\mu$ is the limit of the laws $\nu^{Q_k}$, where $Q_k$ is the poset formed by the first $k$ elements of~$\omega$. This is contained in \cite[Theorems~7.2 and~7.3]{BL1}, whose proofs do not use that labels are distinct. We recall the argument. Let $\mathcal{G}_k$ be the $\sigma$-field of Borel sets that are invariant under $\Lambda_k$. By~\eqref{eq:group}, $\nu^k(h)$ is the mean of $h$ over a finite group that preserves $\mu$, so $\nu^k(h) = \EE_\mu[h \mid \mathcal{G}_k]$ for every $h \in C(\Omega)$. By the convergence theorem for reversed martingales, $\nu^k(h) \to \EE_\mu[h \mid \bigcap_k \mathcal{G}_k]$ almost surely. A set in $\bigcap_k \mathcal{G}_k$ is invariant under every $s_i$, so it has $\mu$-measure $0$ or $1$ because $\mu$ is extremal. The limit is thus $\mu(h)$, simultaneously for all $h$ in a countable dense subset of $C(\Omega)$, for almost every~$\omega$.

The set of these limits is closed: if $\mu_n \to \mu$ and each $\mu_n$ is a limit of laws $\nu^Q$ with $\abs{Q} \to \infty$, then a diagonal choice gives posets $Q_n$ with $\abs{Q_n} \ge n$ and $\nu^{Q_n} \to \mu$. Finally, the order-invariant measures are the probability measures on a compact metrizable space that are invariant under a countable group of homeomorphisms. They form a compact Choquet simplex~\cite[Section~12]{Phe}: if $\mu$ and $\mu'$ are finite invariant measures, then so is $(\mu-\mu')^+$, by uniqueness of the Jordan decomposition, so the finite invariant measures form a lattice cone. The set of extreme points is closed, so the simplex is a Bauer simplex.
\end{proof}

\section{Central measures on the graph of finite down-sets}\label{sec:vershik}

\begin{proof}[Proof of Corollary~\ref{cor:vershik}]
A path from $\emptyset$ in $\Gamma(P)$ is a sequence $p_1 p_2 \cdots$ of distinct elements of $P$ whose initial segments are down-sets. The paths from $\emptyset$ to a finite down-set $D$ are thus the linear extensions of $D$. The space $\mathcal{T}$ of infinite paths is compact, because the levels of $\Gamma(P)$ are finite. The poset $P$ is countable, because each of its elements lies in a finite down-set and there are countably many of these. So we can choose an injective map $c \colon P \to [0,1]$. Let $\Phi \colon \mathcal{T} \to \Omega$ send the path $p_1 p_2 \cdots$ to the outcome with labels $c(p_1), c(p_2), \dots$ in which $a <_\omega b$ if and only if $p_a < p_b$ in $P$; this relation implies $a < b$ because initial segments are down-sets. The map $\Phi$ is continuous and injective, so it is a homeomorphism onto a closed set $\Phi(\mathcal{T}) \subseteq \Omega$.

Rearranging the first $n$ elements of a path according to a linear extension of $\{p_1, \dots, p_n\}$ gives a path with the same vertices from level $n$ on, and all such paths are obtained in this way. Hence, if $\kappa$ is central, integrating over the vertices from level $n$ on gives~\eqref{eq:inv} for $\Phi_*\kappa$ with $k=n$. Conversely, suppose that $\Phi_*\kappa$ satisfies~\eqref{eq:inv} for all $k$ and $h$. Let $f$ be a bounded Borel function on $\mathcal{T}$; we identify it with $f \circ \Phi^{-1}$ on $\Phi(\mathcal{T})$, extended by $0$ to~$\Omega$. Let $K_n f$ be its average over the rearrangements of the first $n$ elements, and let $B$ be an event that depends only on the vertices from level $n$ on. Then $K_n(\mathbf{1}_B f) = \mathbf{1}_B K_n f$, so~\eqref{eq:inv} gives $\EE_\kappa[\mathbf{1}_B f] = \EE_\kappa[\mathbf{1}_B K_n f]$. For each vertex at level $n$, $K_n f$ is a finite average of the Borel functions obtained by joining each path from $\emptyset$ to that vertex with the given continuation, so $K_n f$ is a Borel function of the vertices from level $n$ on. Hence it is the conditional expectation of $f$ given them, and $\kappa$ is central. Thus $\kappa$ is central if and only if $\Phi_*\kappa$ is order-invariant. If $\Phi_*\kappa$ is a nontrivial convex combination of two order-invariant measures, then both are carried by $\Phi(\mathcal{T})$, so they are images of central measures. So $\kappa$ is ergodic if and only if $\Phi_*\kappa$ is extremal.

By Corollary~\ref{cor:closed} the extremal measures form a closed set. Those carried by the closed set $\Phi(\mathcal{T})$ also form a closed set, and so do the ergodic central measures. The uniform random paths to vertices $D_n$ of $\Gamma(P)$ correspond to the laws $\nu^{D_n}$, with labels given by $c$. If $\abs{D_n} \to \infty$, convergence of these paths means convergence of the law of the first $k$ steps for every $k$. Since there are finitely many paths of length~$k$, this is equivalent to weak convergence of the laws $\nu^{D_n}$ to a measure carried by $\Phi(\mathcal{T})$. So the weak limits of the paths are ergodic by Theorem~\ref{thm:main}. Conversely, if $\kappa$ is ergodic, then almost every path generates $\Phi_*\kappa$ by the proof of Corollary~\ref{cor:closed}, and $\kappa$ is the limit of the uniform random paths to the vertices of such a path.

Finally, let $\Gamma$ be the Bratteli diagram in Vershik's conjecture. It is the Hasse diagram of a countable distributive lattice $L$, which Vershik represents as the lattice of finite down-sets of a poset. This representation is Birkhoff's theorem. Every vertex $x$ is reached from the initial vertex $\emptyset$ by a finite path, and if $x$ covers $p$, then $y \mapsto (y \wedge p, y \vee p)$ is an injection of $[\emptyset, x]$ into $[\emptyset, p] \times \{p, x\}$ by distributivity. By induction all the intervals $[\emptyset, x]$ are finite, and $L$ is the lattice of finite down-sets of the poset $P$ of its join-irreducible elements other than~$\emptyset$: by Birkhoff's theorem in $[\emptyset, x]$, every $x$ is the join of the elements of $P$ below it, and for a finite down-set $D$ of $P$, an element of $P$ below $\bigvee D$ is below an element of $D$ by distributivity, so it belongs to~$D$. This poset satisfies our assumptions. Each of its elements is above finitely many others because the intervals are finite, it is infinite because $\Gamma$ has no final vertices, and its down-sets of each size are finite in number because $\Gamma$ is locally finite with one initial vertex.

The bijection of \cite[Theorem~1]{V13} between normalized traces and central measures is given by restricting a trace to the commutative subalgebra of continuous functions on~$\mathcal{T}$. It is affine and continuous for the topologies of pointwise convergence on the algebra and of weak convergence of measures, and the set of normalized traces is compact, so it is an affine homeomorphism. Hence the indecomposable traces also form a weakly closed set.
\end{proof}

\section*{Use of AI tools}
The results, the proofs, the Lean formalization and the text were produced with an AI system (Claude Opus~5.5 and~5.6, Anthropic) under the direction and responsibility of the author. The paper was also checked with a second AI system (ChatGPT, OpenAI), which suggested the short proof of Theorem~\ref{thm:dec} and the link with Vershik's conjecture. The paper has not been reviewed by a human specialist.

\end{document}